\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,needspace}
\usepackage[letterpaper,hmargin=1.08in,top=.96in,bottom=.93in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{17568A}
\newcommand{\papertitle}{Factorial sums of totients with arbitrary prime signs}
\usepackage[colorlinks=true,allcolors=linkblue,pdfauthor={twinheterodox},
 pdftitle={\papertitle},pdfsubject={Rational linear independence of factorial sums of arithmetic functions}]{hyperref}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\SF}{\mathcal S}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 3, 2026}

\begin{document}
\maketitle

\begin{abstract}
For each prime \(p\) choose a sign \(\varepsilon_p\in\{-1,1\}\) and put
\(f_\varepsilon(n)=n\prod_{p\mid n}(1+\varepsilon_p/p)\).
We prove that the resulting factorial sums
\(\sum_{n\ge1}f_\varepsilon(n)/n!\), together with \(1\), \(e\), and
\(\sum_{n\ge1}\sigma(n)/n!\), are linearly independent over \(\Q\).
Here \(\sigma(n)\) is the sum of the divisors of \(n\). Taking all signs
negative gives Euler's \(\varphi\), and taking them all positive gives
Dedekind's \(\psi\). This
extends the factorial case of the Erd\H{o}s--Straus independence
theorem for \(\varphi\) and \(\sigma\)~\cite{es}.
For an integer sequence \(h(n)=o(n)\), adjoining \(\sum_{n\ge1}h(n)/n!\)
preserves independence exactly when \(h\) is not eventually constant.
The factorial sum of \(\sigma-\psi\) remains irrational after any
sublinear integer perturbation of its numerators. More generally, the
numerators \(\sum_{d\mid n}(n/d)c_d\) with integer weights \(c_d=o(d)\)
admit such a perturbation giving a rational sum exactly when the weights
have finite support and \(d\mid c_d\) for every \(d\). We determine
the perturbation up to finitely many terms.
\end{abstract}

\section{A sign at each prime}

Write \(\SF(u)=\sum_{n\ge1}u(n)/n!\) for the factorial sum of a
sequence \(u\) whenever the series converges absolutely. Let
\(\sigma(n)\) be the sum of the positive divisors of \(n\), and let
\(\psi(n)=n\prod_{p\mid n}(1+1/p)\) be Dedekind's psi function.
At a squarefree integer \(n\), both functions equal
\(\prod_{p\mid n}(p+1)\). Their first disagreement is at \(4\), where
\(\sigma(4)=7\) and \(\psi(4)=6\). Could their factorial sums differ
by a rational number? We prove that \(\SF(\sigma)-\SF(\psi)\) is irrational.

The factors of \(\psi\) suggest a broader question. Replacing the
plus sign by a minus sign at every prime gives Euler's totient
\(\varphi(n)=n\prod_{p\mid n}(1-1/p)\). In 1974 Erd\H{o}s and Straus
proved a theorem for product denominators \(a_1\cdots a_n\).
At \(a_n=n\) it gives the linear independence of
\(1,\SF(\sigma),\SF(\varphi),\SF(h)\) whenever the integers \(h(n)\)
are nonzero infinitely often and satisfy \(|h(n)|<n^{1/2-\delta}\)
eventually for some \(\delta>0\)~\cite[Theorem~3.7]{es}. Taking
\(h(n)=1\) gives \(\SF(h)=e-1\), so \(1,e,\SF(\sigma),\SF(\varphi)\)
are linearly independent.
What happens if we choose the sign separately at each prime?

\begin{theorem}[Prime signs]\label{thm:signs}
For each assignment of signs \(\varepsilon_p\in\{-1,1\}\) to the primes, put
\[
       f_\varepsilon(n)=n\prod_{p\mid n}\left(1+\frac{\varepsilon_p}{p}\right).
\]
The numbers \(1,e,\SF(\sigma)\) and the numbers \(\SF(f_\varepsilon)\)
indexed by all these assignments are linearly independent over \(\Q\).
For each integer sequence \(h(n)=o(n)\), adjoining \(\SF(h)\) as one
further member preserves linear independence if and only if \(h\)
is not eventually constant.
\end{theorem}

For example, the family remains linearly independent when we adjoin
\(\sum_{n\ge1}\lfloor\sqrt n\rfloor/n!\). Its numerator grows like
\(\sqrt n\) and exceeds the 1974 bound for every \(\delta>0\).
If \(h(n)=H\) eventually, only finitely many terms differ from
\(H/n!\), so \(\SF(h)=H(e-1)+r\) with \(r\in\Q\).

At each prime power \(p^a\) the value \(p^{a-1}(p+\varepsilon_p)\) is
a positive integer at most \(\sigma(p^a)\). Thus
\(f_\varepsilon(n)\le\sigma(n)\le n^2\), ensuring convergence.
The all-negative assignment gives \(\varphi\), and the all-positive
assignment gives \(\psi\). Their factorial sums are therefore jointly
independent with \(1,e,\SF(\sigma)\). In particular,
\begin{equation}\label{eq:opening}
           \SF(\sigma)-\SF(\psi)
           =\sum_{n\ge1}\frac{\sigma(n)-\psi(n)}{n!}
           \ \notin\Q .
\end{equation}

We prove Theorem~\ref{thm:signs} in Section~\ref{sec:signs}. We first
prove \eqref{eq:opening} directly, by asking what rationality of a
factorial sum would imply about its tails.

For integer numerators \(u(n)\), multiplication by \((k-1)!\) clears
the denominators of the terms with \(n<k\) and changes the \(k\)th
term to \(u(k)/k\). Erd\H{o}s and Straus characterized rational sums
by successive integer tails \cite[Theorem~2.1]{es}. To control the terms
past the first one in our tail, we use the factorial case of Han\v{c}l
and Tijdeman's limit-point criterion
\cite[Theorem~2.1 and Remark~2]{ht-cantor}.

\begin{lemma}[Factorial tails]\label{lem:tail}
Suppose that \(u(n)\) are integers and \(u(n)=o(n^2)\). Then
\[
 T_k=(k-1)!\sum_{n\ge k}\frac{u(n)}{n!}=\frac{u(k)}k+o(1).
\]
If \(\SF(u)\) is rational, \(T_k\) is an integer for all sufficiently
large \(k\), and every finite subsequential limit of \(u(k)/k\) is
an integer.
\end{lemma}

\begin{proof}
If \(\SF(u)\) is rational, its denominator also divides \((k-1)!\)
for all sufficiently large \(k\). Subtracting the first \(k-1\) terms
of the scaled sum then leaves the integer \(T_k\). To bound the error
made by keeping only its first term, put
\(\eta_k=\sup_{n>k}|u(n)|/[n(n-1)]\). Cancelling the last two factors
of \(n!\) gives, for \(k\ge2\),
\[
 \left|T_k-\frac{u(k)}k\right|
 \le \eta_k (k-1)!\sum_{n\ge k+1}\frac1{(n-2)!}
 =\eta_k\left(1+\frac1k+\frac1{k(k+1)}+\cdots\right)
 \le 2\eta_k .
\]
The parenthesized series is bounded by the geometric series of ratio
\(1/k\), and \(u(n)=o(n^2)\) gives \(\eta_k\to0\). If the full sum
is rational and \(u(k)/k\) tends to a finite limit along a subsequence,
the integers \(T_k\) on that subsequence tend to the same limit.
\end{proof}

\begin{proof}[Proof of \eqref{eq:opening}]
Take \(u=\sigma-\psi\). At each prime power \(p^a\) with \(a\ge1\),
\(\psi(p^a)=p^a+p^{a-1}\le\sigma(p^a)\). Both functions are
multiplicative, so \(0\le u(n)\le\sigma(n)\le n\tau(n)\le 2n^{3/2}\),
where \(\tau(n)\) counts divisors. The last bound pairs each divisor
\(d\le\sqrt n\) with \(n/d\). Thus Lemma~\ref{lem:tail} applies.

To find a noninteger limit, start from the discrepancy \(7-6=1\)
at \(4\). For every odd prime \(p\), multiplicativity gives
\(u(4p)=(7-6)(p+1)\), since \(\sigma(p)=\psi(p)=p+1\).
At the indices \(k=4p=12,20,28,44,\ldots\), Lemma~\ref{lem:tail}
therefore gives
\[
       T_{4p}=(4p-1)!\sum_{n\ge4p}\frac{u(n)}{n!}
             =\frac{p+1}{4p}+o(1)\longrightarrow\frac14 .
\]
If the full sum \(\SF(u)\) were rational, these tails would be integers
for all large \(p\). Their limit \(1/4\) rules this out and proves
\eqref{eq:opening}. Replacing \(u(n)\) by \(u(n)+h(n)\) for integers
\(h(n)=o(n)\) preserves both
the growth bound \(o(n^2)\) and the limit \(1/4\), so the perturbed
sum is irrational as well.
\end{proof}

The same values \(u(4p)=p+1\) put the numerator \(\sigma-\psi\)
outside the auxiliary-numerator bound of Erd\H{o}s and Straus.

Theorem~\ref{thm:signs} gives a continuum of independent sums. Changing
just one sign lets us separate the even and odd parts of Euler's totient
sum. Start with \(\varphi\) and change the sign at \(2\).
For odd \(n\) the value stays
\(\varphi(n)\). For even \(n\) it becomes \(3\varphi(n)\), since
\((1+1/2)/(1-1/2)=3\). If \(E\) and \(O\) denote the even and odd
parts of \(\SF(\varphi)\), the two assignments give \(E+O\) and
\(3E+O\). Their difference recovers \(2E\), and knowing \(E\)
recovers \(O\). This invertible rational change of variables proves
that \(1,E,O\) are linearly independent. For the related factorial
sums with numerators \(\sigma_k(n)=\sum_{d\mid n}d^k\), independence
holds jointly over \(k\ge0\) and the residue classes of \(n\) for
any fixed modulus \cite[Theorem~3]{mixed}.

\section{Which divisor weights can give a rational sum?}\label{sec:weights}

In the proof of \eqref{eq:opening}, the ratios at the large indices
\(4p\) approached the ratio at the small index \(4\). To prove
Theorem~\ref{thm:signs} we need the same observation at an arbitrary
index \(m\), for the numerator of a proposed rational relation. The
divisors make this possible. For example,
\[
  \frac{\sigma(n)}n=\sum_{d\mid n}\frac1d,\qquad
  \frac{\psi(n)}n=\sum_{\substack{d\mid n\\d\ {\rm squarefree}}}\frac1d .
\]
The first identity pairs \(d\) with \(n/d\). In the second, expanding
the product for \(\psi(n)/n\) uses each prime at most once. At \(4p\)
only the nonsquarefree divisors \(4\) and \(4p\) contribute to the
difference, giving \(1/4+1/(4p)\).

Give each divisor \(d\) an integer weight \(c_d\), and write
\begin{equation}\label{eq:weights}
       B(n)=\sum_{d\mid n}\frac{c_d}{d},\qquad
       F_c(n)=nB(n)=\sum_{d\mid n}\frac nd\,c_d .
\end{equation}
We assume \(c_d=o(d)\). Then \(|c_d|\le Cd\) for some \(C\), so the
sum of the absolute contributions to \(F_c(n)\) is at most
\(Cn\tau(n)\le 2Cn^{3/2}\). We can collect the absolutely convergent
factorial sum by divisors. A unit of weight at \(d\) contributes at
\(n=d,2d,3d,\ldots\), with respective numerators \(1,2,3,\ldots\).
Calling its factorial sum \(K_d\) gives
\begin{equation}\label{eq:kernel}
       K_d=\sum_{j\ge1}\frac{j}{(dj)!},\qquad
       \SF(F_c)=\sum_{d\ge1}c_dK_d .
\end{equation}

We ask when these contributions can add up to a rational number, and
what changes if we add integers \(h(n)=o(n)\) to the numerators.
Even a bounded change can matter. If \(c_1=1\) is the only nonzero
weight, then \(F_c(n)=n\) and its factorial sum is \(e\). Subtracting
one from each numerator gives \(\sum_{n\ge1}(n-1)/n!=1\), by
telescoping. The reason extends to every \(B\). Division by \(n!\)
turns \(nB(n)\) into \(B(n)/(n-1)!\), putting it over the same
denominator as the perturbation at the preceding index. Shifting the
summation index gives
\begin{equation}\label{eq:carry}
       \SF(F_c+h)= B(1)+\sum_{n\ge1}\frac{h(n)+B(n+1)}{n!}.
\end{equation}
For example, if \(c_2=2\) is the only nonzero weight, then \(B(n)\)
is one at even indices and zero at odd indices. Subtracting one from each
odd numerator pairs \(-1/(2j-1)!\) with \(2j/(2j)!\), giving zero
for every pair. This is the correction \(h(n)=-B(n+1)\) in the
following criterion.

\Needspace{9\baselineskip}
\begin{theorem}[Divisor weights and sublinear perturbations]\label{thm:divisor}
Let \(c_d=o(d)\) be integers, and let \(B,F_c,K_d\) be as in
\eqref{eq:weights} and \eqref{eq:kernel}.
\begin{enumerate}
\item For every nonzero sequence \(c\), the number
      \(\sum_{d\ge1}c_dK_d\) is irrational.
\item For integers \(h(n)=o(n)\), the sum \(\SF(F_c+h)\) is rational
      if and only if
      \[
      \begin{gathered}
      c\ \text{has finite support},\qquad d\mid c_d\ \text{for every }d,\\
      h(n)=-B(n+1)\quad\text{for all sufficiently large }n .
      \end{gathered}
      \]
\end{enumerate}
\end{theorem}

\begin{proof}
Suppose that \(\SF(F_c+h)\) is rational. The bound on \(F_c(n)\)
allows us to apply Lemma~\ref{lem:tail}. The normalized numerator is
\(B(n)+h(n)/n\), and \(h(n)/n\to0\). Hence the distance from \(B(n)\)
to the nearest integer tends to zero.

\emph{Recovering the weights.}
We can now force \(B(m)\) to be an integer at every fixed \(m\).
Keep \(m\) fixed and let \(p\) run through the primes that do not
divide it. Every divisor of \(mp\)
is uniquely either \(d\) or \(pd\) for some \(d\mid m\), so
\begin{equation}\label{eq:return}
             B(mp)=B(m)+\sum_{d\mid m}\frac{c_{pd}}{pd}
                 \longrightarrow B(m)
                 \qquad (p\to\infty,\ p\ {\rm prime}).
\end{equation}
There are only finitely many terms in the error, and \(c_j/j\to0\).
The numbers \(B(mp)\) approach the integers, so their limit \(B(m)\)
is an integer. This holds for every \(m\). M\"obius inversion of the
divisor sum in \eqref{eq:weights} now gives
\[
             \frac{c_d}{d}=\sum_{a\mid d}\mu(d/a)B(a)\in\Z ,
\]
where \(\mu\) denotes the M\"obius function. These integers tend to
zero and hence vanish eventually. We have proved \(d\mid c_d\) for
every \(d\) and finite support of \(c\).

\emph{Determining the perturbation.}
Under these two conditions \(B(n)\) is a finite integer linear
combination of divisibility indicators \(\mathbf 1_{d\mid n}\). It
is therefore bounded and periodic. The shifted numerators
\(v(n)=h(n)+B(n+1)\) in \eqref{eq:carry} are integers with \(v(n)=o(n)\).

A factorial sum with such small integer numerators is rational exactly
when they eventually vanish. Indeed, if \(\SF(v)\) is rational,
Lemma~\ref{lem:tail} gives integer tails \(T_k=v(k)/k+o(1)\) for
all large \(k\). They tend to zero, so they vanish eventually.
Removing the first term of the tail gives
\(v(k)=kT_k-T_{k+1}\), hence \(v(k)=0\) eventually. The converse
follows because a finite sum is rational. This small-numerator
criterion is recorded by Han\v{c}l and Tijdeman
\cite[Lemma~2.2]{ht-factorial}. When infinitely many numerators are
nonzero, Oppenheim treats two cases. Theorem~4 applies if the nonzero
terms eventually have the same sign, after negating the tail if needed.
Theorem~8 applies if both signs occur arbitrarily late
\cite[pp.~237--239]{oppenheim}.

Since \(B(1)\) is an integer, rationality in \eqref{eq:carry} forces
\(v(n)=0\) eventually, which is the third condition \(h(n)=-B(n+1)\).
Conversely, the three conditions make the right side of \eqref{eq:carry}
a finite rational sum. This proves the second assertion. For \(h=0\),
rationality makes \(B\)
eventually zero. Periodicity gives \(B=0\) everywhere, and inversion
then gives \(c=0\). This proves the first assertion.
\end{proof}

For instance, any two distinct subsets of the positive integers give
subseries of \(\sum_d K_d\) whose difference is irrational. The
difference of their indicator sequences is a nonzero choice of weights
in \(\{-1,0,1\}\).

\section{Proof of the prime-sign theorem}\label{sec:signs}

For a sign assignment \(\varepsilon\), expand the product for
\(f_\varepsilon(n)/n\). Each subset of the primes dividing \(n\)
contributes its product of signs divided by its product of primes.
Thus \(f_\varepsilon=F_{\chi_\varepsilon}\) in \eqref{eq:weights}, where
\[
 \chi_\varepsilon(d)=
 \begin{cases}
  \prod_{p\mid d}\varepsilon_p,&d\text{ squarefree},\\
  0,&d\text{ divisible by a prime square}.
 \end{cases}
 \qquad \chi_\varepsilon(1)=1 .
\]
In particular, these weights are bounded. Theorem~\ref{thm:divisor}
says that if a linear combination of these functions with integer
coefficients has a rational factorial sum, its combined weights vanish
at all large divisors, even in the presence of a sublinear perturbation.
How can the large divisors distinguish two assignments that differ
only at a small prime?

Return to the two assignments used to separate the even and odd parts of
\(\SF(\varphi)\). Both take the sign \(-1\) at every odd prime \(q\),
and their signs at \(2\) are \(-1\) and \(+1\), respectively. A
combination with coefficients \(s,t\) therefore has weight \(-s-t\)
at \(q\) and \(s-t\) at \(2q\). If both weights vanish, \(s=t=0\).
The prime \(q\) can be arbitrarily large. The same device lets us
distinguish a finite list of assignments using the primes where they
differ.

\begin{proof}[Proof of Theorem~\ref{thm:signs}]
Take distinct assignments \(\varepsilon^{(1)},\ldots,\varepsilon^{(r)}\)
and abbreviate their functions and divisor weights by \(f_i\) and
\(\chi_i\). Fix an integer sequence \(h(n)=o(n)\). A dependence with
\(1\) is equivalent, after clearing denominators, to a nonzero
integer combination of the other members having a rational value.
Write that combination as the factorial sum of
\(a\sigma(n)+bn+\sum_i a_i f_i(n)+k h(n)\).
Here \(\sum_{n\ge1}n/n!=e\), and \(k=0\) tests the original family.
Treat \(k h(n)=o(n)\) as the perturbation in Theorem~\ref{thm:divisor}.
In the remaining numerator, \(\sigma\) has weight \(1\) at every
divisor and \(n\) has weight \(1\) only at \(d=1\). The combined
divisor weights are therefore
\begin{equation}\label{eq:relation}
           c_d=a+b\mathbf 1_{d=1}+\sum_{i=1}^r a_i\chi_i(d).
\end{equation}
Suppose the factorial sum is rational. The weights in
\eqref{eq:relation} are bounded, so Theorem~\ref{thm:divisor} gives
\(c_d=0\) for all sufficiently large \(d\). At a large prime square
\(d=p^2\) the only surviving weight is \(a\). Hence \(a=0\).

For each pair of assignments, choose a prime at which they differ.
Let \(P\) be the resulting finite set and \(D=\prod_{p\in P}p\).
As in the example at \(2\), we want to read the signs at these
possibly small primes using indices where the combined weight is zero.
Choose a single prime \(q\notin P\) large enough that \(c_m=0\) for
every \(m\ge q\). For every \(d\mid D\) the index \(qd\) is squarefree,
and \(\chi_i(qd)=\varepsilon_q^{(i)}\chi_i(d)\). Equation~\eqref{eq:relation}
at \(qd>1\) becomes
\[
       0=\sum_{i=1}^r a_i\varepsilon_q^{(i)}\chi_i(d)
           \qquad(d\mid D).
\]
The sign at \(q\) is fixed for each \(i\). To isolate the \(j\)th
coefficient multiply by \(\chi_j(d)\) and sum over \(d\mid D\).
Including or omitting each prime of \(P\) in the divisor \(d\) gives
\[
       \sum_{d\mid D}\chi_i(d)\chi_j(d)
         =\prod_{p\in P}(1+\varepsilon_p^{(i)}\varepsilon_p^{(j)}).
\]
For \(i\ne j\) the prime chosen for this pair makes one factor zero.
For \(i=j\) the product is \(2^{|P|}\). Thus
\(2^{|P|}a_j\varepsilon_q^{(j)}=0\), which forces \(a_j=0\) for
each \(j\). For a single assignment this uses the empty product \(D=1\)
and just the equation at \(q\).\footnote{From the accompanying source
directory, \texttt{python3 checks/check\_examples.py} tests these
coefficient identities with \(P=\{2,3,5\}\) and \(q=7\), including both
possible signs at \(7\) for every assignment on \(P\).}

It remains to decide when \(b e+k\SF(h)\) is rational.
Only \(c_1=b\) can remain, so \(B(n)=b\) for all \(n\).
Theorem~\ref{thm:divisor} now says that rationality is equivalent to
\(k h(n)=-b\) for all sufficiently large \(n\). If \(k=0\), this gives
\(b=0\), proving independence of the original family. If \(k\ne0\),
then \(h(n)=-b/k\) eventually. Conversely, if \(h(n)=H\) eventually,
the sequence \(h(n)-H\) has finite support, so
\(\SF(h)-H(e-1)\in\Q\). This gives the dependence in the exceptional
case and proves both assertions.
\end{proof}

In particular, take any integer combination of \(n,\sigma(n)\) and
finitely many distinct \(f_\varepsilon(n)\), with a nonzero coefficient
on \(\sigma\) or on one of the \(f_\varepsilon\). Its factorial sum
remains irrational after adding any integers \(h(n)=o(n)\) to the
numerators. This includes every nonzero integer combination of
\(\SF(\sigma),\SF(\varphi)\) and \(\SF(\psi)\).

The word \emph{totient} here has its classical meaning. Vaidyanathaswamy
\cite[pp.~612, 614]{vaid} used it for the Dirichlet convolution of one
completely multiplicative function with the Dirichlet inverse of another.
Indeed, take \(g\) completely multiplicative with \(g(p)=-\varepsilon_p\).
Its Dirichlet inverse at \(d\) is \(\mu(d)g(d)=\chi_\varepsilon(d)\).
Convolving with \(n\mapsto n\) in \eqref{eq:weights} gives \(f_\varepsilon\),
as in Haukkanen's formulation \cite[p.~886]{haukkanen}.

\section{Other divisor weights and the growth threshold}

\paragraph{An integer in every local factor.}
For a fixed integer \(t\), put \(g_t(n)=n\prod_{p\mid n}(1+t/p)\).
The values \(t=-1,0,1\) give \(\varphi(n),n,\psi(n)\), respectively.
Here the number of distinct primes in a squarefree divisor determines
its weight. Varying that number will distinguish the parameters.

\begin{corollary}\label{cor:parameter}
The numbers \(1,\SF(\sigma)\) and \(\SF(g_t)\) for \(t\in\Z\) are
linearly independent over \(\Q\).
\end{corollary}

\begin{proof}
Expanding \(g_t(n)/n\) gives weight \(t^j\) at a product of \(j\)
distinct primes and zero at any divisor containing a prime square.
The weight at \(1\) is always \(1\). To apply Theorem~\ref{thm:divisor},
we must allow for \(|t|>1\). Each prime \(p>t^2\) in a squarefree
divisor \(d\) contributes \(|t|\le\sqrt p\), and the finitely many
smaller primes contribute at most a constant depending on \(t\).
Hence the absolute weight is at most \(C_t\sqrt d=o(d)\), also for
\(t=0\). Every finite integer combination still has sublinear weights.

Suppose such a combination has rational factorial sum. The unperturbed
part of Theorem~\ref{thm:divisor} makes its combined weight zero at
\emph{every} divisor. At \(d=4\) this sets the coefficient of
\(\sigma\) to zero. Let \(t_1,\dots,t_r\) be the distinct remaining
parameters, with coefficients \(a_1,\ldots,a_r\). Evaluating the
weights at \(d=1\), at a prime, at a product of two distinct primes,
and so on gives
\[
      \sum_{i=1}^r a_i t_i^j=0 \qquad (0\le j<r),
\]
where the first equation is \(\sum_i a_i=0\). The Vandermonde
determinant \(\prod_{i<j}(t_j-t_i)\) is nonzero, so all \(a_i\) vanish.
\end{proof}

\paragraph{Why sublinear growth is sharp.}
How large must integer weights be before an infinite combination of
the \(K_d\) can be rational? Choose a positive integer \(M\) and
prescribe \(F_c(M)=1\) and \(F_c(n)=0\) for \(n\ne M\). Then \(B(M)=1/M\) and
\(B(n)=0\) elsewhere. Inverting \eqref{eq:weights} forces
\(c_{Mt}=t\mu(t)\) for \(t\ge1\) and \(c_d=0\) off the multiples of
\(M\). Indeed, substituting back gives
\[
          F_c(Mu)=u\sum_{t\mid u}\mu(t)=\mathbf 1_{u=1}.
\]
Given any \(\delta>0\), choose \(M\ge 1/\delta\). These weights satisfy
\(|c_d|\le d/M\le\delta d\), but their factorial sum is \(1/M!\).
At \(d=Mp\) for prime \(p\) we have \(|c_d|/d=1/M\). Thus an arbitrarily
small positive linear bound already allows infinitely supported rational
examples.

\paragraph{The classical finite-support case.}
For finite sets of divisors one can say more about the numbers
\(K_d=\sum_{j\ge1}j/(dj)!\). Using \(j/(dj)!=1/[d(dj-1)!]\)
selects the exponents congruent to \(-1\) modulo \(d\) from the
exponential series. The roots-of-unity filter gives Olivier's formula
\cite[p.~245, (18)]{olivier} in the normalization
\[
           K_d=\frac1d\sum_{\substack{m\ge0\\m\equiv-1\pmod d}}\frac1{m!}
               =\frac1{d^2}\sum_{\zeta^d=1}\zeta e^\zeta .
\]
Consider a finite linear relation among \(1\) and the \(K_d\) with
algebraic coefficients. Let \(D\) be the largest index with nonzero
coefficient. For a primitive \(D\)th root \(\zeta\), the exponential
\(e^\zeta\) occurs only in \(K_D\), with coefficient \(\zeta/D^2\ne0\).
The constant \(1=e^0\) has a different exponent. The
Lindemann--Weierstrass theorem \cite[\S3, III]{weierstrass} gives
linear independence of exponentials at distinct algebraic exponents
over the algebraic numbers, ruling out the relation. This classical
argument uses a largest index \(D\). For the infinite sums in
Theorem~\ref{thm:divisor}, the limit along \(mp\) in \eqref{eq:return}
determines \(B(m)\) at every fixed \(m\). M\"obius inversion then
recovers the divisor weights.

\section*{Verification}
Two AI research agents reviewed the initial December~3, 2026 manuscript.
One checked all the proofs, and the other reviewed the opening three
sections for exposition and historical attribution. An independent audit
of the subsequent December~3 version with one auxiliary prime checked
all the proofs, including the criterion for adjoining \(\SF(h)\), and
reproduced its PDF byte for byte. The accompanying program checks the
divisor identities through \(n=2400\), six examples at the linear-growth
boundary and all sixteen sign assignments on four primes.

\end{document}